\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}\ifdefined\pdfmapfile\pdfmapfile{+ps2pk35.map}\fi}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Six-state reconstruction of Kramers ground-space geometry from energy minima},pdfauthor={Mark Gladden},pdfsubject={C110 / GRR01}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\scal}{sc}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\spanop}{span}
\newcommand{\Ng}{n_{\mathrm g}}
\newcommand{\gp}{g_{\mathrm p}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\Emin}{\lambda_{\min}}

\title{Six-state reconstruction of Kramers ground-space geometry\\from energy minima}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We ask how much of a collection of degenerate ground spaces can be recovered from ground energies alone. A static controller coherently selects among a labelled menu of Hamiltonians; its transitions act as the identity on the unknown system. Assume rank-two ground spaces with a common Kramers structure, a known lower native gap, and pair overlaps bounded away from zero. Six simultaneous controller states suffice for arbitrarily accurate reconstruction up to one common isometry. Five fail in the worst case, even with complex controllers, arbitrary strengths, repeated labels, and adaptive queries. The upper protocol uses real controllers and $O(m^4)$ raw readings for $m$ native labels. Pair and closed-walk readings recover quaternionic invariants; one optional short walk resolves orientation when the data support that decision. Explicit deterministic bounds remain valid when the imaginary gain vectors or the full physical Gram matrix lose rank. A two-sign pilot also protects the lowest compressed doublet, enabling two-strength cancellation of excitation bias without assumptions on the upper excitation spectrum. At fixed gap and overlap parameters with exact control, the resulting invariant-error budget improves from $O(\eta^{1/2})$ to $O(\eta^{2/3})$ for absolute energy error $\eta$. The bounds are sufficient guarantees for this instrument and decoder; they do not establish optimal precision, sample complexity, or experimental feasibility.
\end{abstract}
\vspace{0.6em}]
\section{Introduction}\label{sec:intro}
A collection of quantum ground spaces has a relative geometry that is unchanged by a common change of basis. Can that geometry be recovered when the only observation is a ground energy? We study a trusted access model in which a small controller coherently selects among fixed native Hamiltonians. Off-diagonal controller couplings connect different labels while acting as the identity on the unknown system. Their low-energy compression contains the overlaps of the native ground spaces, so even a scalar minimum can carry relational information.

Our main result identifies the required simultaneous controller width: six states suffice for compatible Kramers ground doublets, and five do not suffice over the full promised class. The lower example remains indistinguishable at every strength, even with complex static controllers and adaptive queries. The constructive protocol uses only real controllers. Its reading count grows as $O(m^4)$ with the number $m$ of native labels; the number six counts simultaneous controller states, including repeated occurrences of a label.

The mechanism has three stages. A two-state controller measures a pair overlap. A normalized controller ring converts a closed-walk quaternionic trace into its lowest energy slope. These traces determine a Gram matrix of three-dimensional imaginary gain vectors, leaving at most a common reflection. A quantitative short-walk lemma shows that a physically distinct reflection is visible with width at most six. Near coplanarity, where an orientation decision becomes unstable, the decoder instead bounds the geometric error of leaving it unresolved. Positivity repair then produces actual projectors on a common output space.

Finite strength introduces a second difficulty: unknown excited states bias the measured slope. We first bound that bias using only a lower native gap. We then show how two real sign pilots protect a lowest compressed doublet before applying two-strength extrapolation. The protection is essential because a native gap alone does not prevent competing first-order ground sectors from exchanging order.

\paragraph{Relation to earlier work.}
The invariant geometry underlying these steps is established. Chien and Waldron characterize projective unitary equivalence of frames by Bargmann products~\cite{chien2016}. Oszmaniec, Brod, and Galv\~ao turn relational invariants into measurable cycle tests with direct access to quantum states~\cite{oszmaniec2024}. King, Mixon, and Waldron give algorithms for deciding isomorphism of tuples of subspaces supplied as mathematical data~\cite{king2026}. Here the unknown subspaces must instead be inferred from minima of the routed Hamiltonians in Section~\ref{sec:model}.

Quaternionic congruence already involves positive Gram matrices and proper congruence of associated sphere configurations~\cite{brehm2001}. Et-Taoui and Fruchard explicitly report an earlier at-least-six superposability obstruction in quaternionic projective space~\cite[p.~472]{ettaoui2009}. Our width lower bound gives an explicit realization of that type of geometric obstruction in the stated energy-query model. The original full text of Ref.~\cite{brehm2001} was unavailable for this comparison; the attribution here uses its abstract and the cited later account. The supplied proof does not depend on an unread theorem.

Waldron's quaternionic frame treatment gives reduced cycle products and a necessary cycle-basis criterion for projective unitary equivalence~\cite[Sec.~5]{waldron2025}. Noncommutativity requires compatible conjugations across the gains. Our complete-overlap assumption allows that collective information to be recovered using repeated-label words and the orientation witness; we do not assert a converse for arbitrary quaternionic frame graphs.

The ring spectrum is the standard quaternionic gain-cycle formula, explicit in Coble's Theorem~3.6~\cite{coble2020} and treated in the later gain-graph literature~\cite{belardo2022,cavaleri2022}. The remaining orientation is familiar from $\SU(2)$ trace constraints~\cite{watson1994}. Likewise, Gram perturbation and Procrustes analysis~\cite{pumir2021,arias2020}, degenerate effective Hamiltonians~\cite{bravyi2011}, and Richardson extrapolation~\cite{temme2017} supply established tools. The results here concern their realization and quantitative combination under the restricted energy instrument: bounded-width visibility, recovery through rank changes, and an enforceable compressed gap.

Section~\ref{sec:model} states the access assumptions and sharp width theorem. Sections~\ref{sec:invariants}--\ref{sec:width} explain the exact invariants and lower fixtures. Sections~\ref{sec:recovery}--\ref{sec:protected} give finite-reading guarantees, and Section~\ref{sec:discussion} separates resources, numerical evidence, and limitations. Detailed proofs are in the appendices. Results about different access models remain in the supplementary deferred-findings note.

\section{Access model and conclusions}\label{sec:model}
\subsection{Native ground geometry}
Let $H_0,\ldots,H_{m-1}$ be Hermitian operators on an unknown finite-dimensional complex Hilbert space $\mathcal H$, with $m\ge2$. Their ground energies are centered at zero. Write $P_i$ for their ground projections and assume
\begin{equation}\label{eq:native}
 H_iP_i=0,\qquad \rank P_i=2,\qquad
 H_i\ge\Delta(I-P_i),\quad \Delta>0.
\end{equation}
We assume compatible isometric ground frames $Q_i:\C^2\to\mathcal H$ such that
\begin{equation}\label{eq:gram}
 \begin{aligned}
 G_{ij}&=Q_i^*Q_j=r_{ij}U_{ij},\quad U_{ij}\in\SU(2),\\
 &\rho\le r_{ij}\le1\qquad(i\ne j),
 \end{aligned}
\end{equation}
where $0<\rho\le1$, $G_{ii}=I_2$, and $U_{ji}=U_{ij}^*$. A common Kramers antiunitary on the joint ground span, with square $-I$ and preserving the ground planes, gives this quaternionic ground structure. Neither the excitation spectra nor the full $H_i$ are required to share that symmetry. No upper bound on excitation energies, irreducibility assumption, or commutant-gap assumption is imposed.

The overlap radius has a direct geometric meaning:
$P_iP_jP_i=r_{ij}^2P_i$ and $\tr(P_iP_j)=2r_{ij}^2$.
Thus the two principal angles of a pair agree, with cosine $r_{ij}$; the gain $U_{ij}$ records how compatible frames are related.

The complete nonzero-overlap promise in \eqref{eq:gram} is material. General rank-two subspaces need not be isoclinic, and the results below do not cover arbitrary anisotropic overlaps or missing overlap edges. ``Rank-uniform'' will refer to the imaginary gain coordinates and the active Gram matrix, not to an unknown native ground multiplicity.

\subsection{A static coherent query}
A controller with $k$ basis states is assigned a label list $\ell=(\ell_1,\ldots,\ell_k)$. Repeated labels are allowed: they occupy different controller states. For a Hermitian controller matrix $K$ and strength $h>0$, the ideal joint Hamiltonian is
\begin{equation}\label{eq:routing}
 L_{\ell,K}(h)=\bigoplus_{a=1}^{k} H_{\ell_a}
                 +hK\otimes I_{\mathcal H}.
\end{equation}
The observation is $E_{\ell,K}(h)=\Emin L_{\ell,K}(h)$, a scalar minimum, not an eigenvector or an excited level. The transitions in \eqref{eq:routing} are calibrated identities on the system. They are not arbitrary unknown inter-subspace maps.

For the constructive protocols, $K$ is real symmetric, $\norm K\le1$, and $k\le6$. An actual reading satisfies
\begin{equation}\label{eq:reading}
 \abs{y_{\ell,K}(h)-E_{\ell,K}(h)}\le\eta+h\beta.
\end{equation}
Here $\eta$ includes absolute scalar-readout error and residual centering error bounded in operator norm for the query. The bound $\beta$ allows an implemented Hermitian controller $\wt K$ with $\norm{\wt K-K}\le\beta$; it need not remain real. Errors may be correlated, adaptive, and adversarial. The native Hamiltonians are fixed during a run. The counts below exclude the separate task of establishing the trusted gap, rank, overlap, centering, and routing promises.

\subsection{What is reconstructed}
Let $\mathcal S=\spanop_i\operatorname{ran}P_i$. The output is a tuple of physical rank-two projectors $\wh P_i$ on $\C^{2m}$. Its guarantee is the existence of one isometry $J:\mathcal S\to\C^{2m}$ for which
\begin{equation}\label{eq:metric}
 \max_i\norm{\wh P_i-JP_iJ^*}\le\delta.
\end{equation}
All unlabelled norms are operator norms. Invisible excited spectators are not reconstructed. A rank change can prevent stable identification of $\dim\mathcal S$ while still allowing \eqref{eq:metric}. The universal bound $\delta=1$ is valid but uninformative.

\begin{theorem}[Sharp controller width]\label{thm:sharp}
In the model \eqref{eq:native}--\eqref{eq:routing}, six is the smallest universal maximum controller width for arbitrarily accurate reconstruction of the labelled ground geometry. For each fixed $m,\rho,\Delta$ and desired $\delta>0$, a finite protocol of real norm-at-most-one controllers of width at most six achieves \eqref{eq:metric} at sufficiently small positive strength and sufficiently accurate readings and controls. No fixed positive imaginary-rank, pivot, chirality, or active-Gram eigenvalue lower bound is needed.

Conversely, there are two irreducible six-label menus on $\C^{12}$, with flat unit-gap natives and $r_{ij}=1/8$, whose responses coincide for every width-at-most-five static query, even allowing complex controllers, arbitrary strengths and offsets, repeated labels, and arbitrarily many adaptive queries. No deterministic estimator on these data can guarantee error strictly below $1/1572864$ on both menus.
\end{theorem}

Sharpness is over the whole promised class, witnessed at $m=6$ and $\rho=1/8$; particular menus or narrower parameter classes may need smaller width. The lower bound concerns the prescribed menu. It does not allow arbitrary off-menu affine combinations, time-dependent controls, or general circuits. The constructive finite bound is made explicit in Theorem~\ref{thm:finite} and Appendix~\ref{app:resources}; the lower fixture appears in Section~\ref{sec:width}. Exact limiting slopes provide a transparent algebraic identification argument, but the finite protocol does not treat a limit as one raw energy reading.

\section{From energy minima to relational invariants}\label{sec:invariants}
\subsection{Ground compression and measured overlaps}
Let $P=\bigoplus_aP_{\ell_a}$. The compression acts on $\operatorname{ran}P$. In the selected frames it is represented by
\begin{equation}\label{eq:compression}
 A_{\ell,K}=[K_{ab}G_{\ell_a\ell_b}],\qquad
 \mu_{\ell,K}=\Emin A_{\ell,K}.
\end{equation}
For $\norm K\le1$ and $0<h\le\Delta/4$, the variational principle and a ground/excited block estimate give
\begin{equation}\label{eq:compressionerror}
 h\mu_{\ell,K}-\frac{2h^2}{\Delta}
 \le E_{\ell,K}(h)\le h\mu_{\ell,K}.
\end{equation}
Indeed, the off-diagonal block has norm at most $h$, and the excited lower edge is separated from $h\mu_{\ell,K}$ by at least $\Delta-2h\ge\Delta/2$. Minimizing the resulting two-by-two quadratic form proves the lower bound. In particular $E(h)/h\to\mu$ as $h\downarrow0$.

Use a common strength $\varepsilon$ and set
\begin{equation}\label{eq:uone}
 u=\frac{2\varepsilon}{\Delta}+\frac{\eta}{\varepsilon}+\beta,
 \qquad \tau=\frac{72u}{\rho}.
\end{equation}
Then $\abs{y/\varepsilon-\mu}\le u$. The width-two controller with off-diagonal entries $-1$ has compressed eigenvalues $\pm r_{ij}$, each twice. Thus
\begin{equation}\label{eq:pairread}
 \wh r_{ij}=\clip_{[\rho,1]}(-y_{ij}/\varepsilon),
 \qquad \abs{\wh r_{ij}-r_{ij}}\le u.
\end{equation}
The radii are measured, not supplied as exact side information.

\subsection{Normalized rings}
For a closed word $w=(i_0,\ldots,i_{L-1})$, let
\begin{equation}\label{eq:holonomy}
 W(w)=U_{i_0i_1}\cdots U_{i_{L-1}i_0},
 \qquad t(w)=\tfrac12\tr W(w).
\end{equation}
We use $3\le L\le6$ and disallow equal consecutive labels, including the closing pair. Other repetitions are allowed. Set $\kappa=\rho/2$ and put a real ring edge $-\kappa/\wh r_{ij}$ on each adjacent controller pair. Its absolute row sums are at most one.

With exact radii, a block-diagonal gauge moves all gains to the closing edge. If $W$ has eigenvalues $e^{\pm i\phi}$, $0\le\phi\le\pi$, the two twisted scalar rings give
\begin{equation}\label{eq:cyclespectrum}
 \mu_{\mathrm{ring}}=-2\kappa\cos(\phi/L),\qquad
 t(w)=T_L\!\left(-\frac{\mu_{\mathrm{ring}}}{2\kappa}\right),
\end{equation}
where $T_L$ is the Chebyshev polynomial. This is the standard quaternionic gain-cycle spectrum~\cite{coble2020,belardo2022}, here used as a ground-minimum readout. It is not a new holonomy--spectrum identity.

Using \eqref{eq:pairread}, the calibrated compression differs from the exactly normalized ring by norm at most $u$: each edge-block error is at most $u/2$, and each row has two edges. Define
\begin{equation}\label{eq:cycleread}
 \wh t(w)=T_L\!\left(\clip_{[-1,1]}
                   \left(-\frac{y_w}{2\kappa\varepsilon}\right)\right).
\end{equation}
The measurement error and radius error each cost at most $u$ in the minimum. Since $\max_{[-1,1]}\abs{T_L'}=L^2$,
\begin{equation}\label{eq:traceerror}
 \abs{\wh t(w)-t(w)}\le L^2u/\kappa\le\tau.
\end{equation}
This accounts for all quantities used to normalize the controller.

\subsection{The remaining orientation}
Gauge the frames so that $U_{0i}=I_2$ for every $i\ne0$. This is possible because all anchor overlaps are nonzero. There remain
$\Ng=\binom{m-1}{2}$ upper nonanchor edges. Write
\begin{equation}\label{eq:quaternion}
 U_e=a_eI_2+i\,v_e\cdot\sigma,
 \qquad a_e\in\R,\ v_e\in\R^3,\quad a_e^2+\norm{v_e}^2=1,
\end{equation}
where $\sigma=(X,Y,Z)$ are the Pauli matrices. Common $\SU(2)$ conjugation acts as a proper rotation on all $v_e$. We retain column-frame notation $Q_i^*Q_j$ throughout.

The anchor triangle $(0,i,j)$ gives $a_e$. For distinct edges $e=(i,j)$ and $f=(k,l)$, the six-state word $(0,i,j,0,k,l)$ gives
\begin{equation}\label{eq:dotread}
 t(0,i,j,0,k,l)=a_ea_f-v_e\cdot v_f.
\end{equation}
Together with $\norm{v_e}^2=1-a_e^2$, these data determine the vector Gram matrix $B=[v_e\cdot v_f]$. Gram recovery is standard: it determines $V=[v_e]$ up to $O(3)$, not necessarily $\SO(3)$~\cite{pumir2021,arias2020}. At vector rank at most two, every such equivalence extends to a proper rotation by reflecting in a perpendicular direction. At rank three, a mirror may remain. The mirror array is defined by $v_e\mapsto-v_e$, with reversed directed edges still assigned adjoints. This is a coordinate reflection, not an assertion of physical antiunitary equivalence.

The distinction between dot invariants and proper orientation is familiar in invariant theory and $\SU(2)$ trace descriptions~\cite{watson1994,pumir2021}. The restricted-access issue is whether the missing information can be obtained by a word of bounded controller width. The next section answers it without a generic-position exception.

\section{Why six states suffice, and five do not}\label{sec:width}
\subsection{A short orientation witness}
For a complete anchored gain array, let $t^\#(w)$ be the half-trace after the mirror operation above. Put
\begin{equation}\label{eq:visibility}
 \begin{aligned}
 H_{\mathrm{vis}}&=\max_{3\le |w|\le6}\abs{t(w)-t^\#(w)},\\
 D_v&=\max_{e,f,g\ \mathrm{distinct}}\abs{\det(v_e,v_f,v_g)}.
 \end{aligned}
\end{equation}
All words in the first maximum satisfy the adjacency condition in Section~\ref{sec:invariants}. Set $D_v=0$ if there are fewer than three vectors.

\begin{lemma}[Six-step visibility]\label{lem:visibility}
For every complete anchored array of unit quaternion gains,
\begin{equation}\label{eq:visibilitybound}
 H_{\mathrm{vis}}\ge D_v/49152.
\end{equation}
The array need not itself be the Gram data of physical subspaces.
\end{lemma}

The proof in Appendix~\ref{app:shortwalk} separates the five possible incidence patterns of three distinct nonanchor edges: a triangle, a path, a star, a wedge with a disjoint edge, and a matching. Triangles and paths give a determinant directly. In the other cases, either a connector already supplies a useful earlier pattern or its small vector part leaves a short word with a noncancelling principal determinant. The quantitative bound avoids testing whether noisy connectors are exactly central.

If $V$ has rank three, then $D_v>0$, so one of these words separates the two mirrors. Its measured half-trace fixes the remaining proper orientation. If $V$ has lower rank, no distinct orientation orbit remains. The aligned full block Gram determines the frames up to a common isometry on their span. Thus exact pair and cycle slopes determine the geometry. Finite readings require the additional stability argument in Section~\ref{sec:recovery}; the exact argument alone does not license a finite zero-error protocol.

\subsection{An indistinguishable six-label pair}
Let $c=1/8$ and define a six-by-six block Gram matrix with diagonal $I_2$, off-diagonal blocks $cU_{ij}$, and only the following nonidentity upper gains:
\begin{equation}\label{eq:matchingfixture}
 U_{01}=iX,\qquad U_{23}=iY,\qquad U_{45}=\pm iZ.
\end{equation}
Block diagonal dominance gives $G\ge3I/8$. The two-column blocks of $G^{1/2}$ are isometric frames $Q_i$ on $\C^{12}$. Set $P_i=Q_iQ_i^*$ and $H_i=I-P_i$. These menus have unit gap, unit norm, common Kramers symmetry, and full active span.

Every proper submenu contains at most two complete special edges. A proper rotation can map their at-most-two prescribed axes to the corresponding axes for the other sign. Its common $\SU(2)$ lift aligns that submenu's Gram matrix; the resulting physical isometry extends to a unitary on $\C^{12}$. Consequently every query involving at most five distinct native labels has exactly the same full joint spectrum on the two menus, for every complex Hermitian controller and every strength. Repetitions do not increase the number of distinct labels. Adaptive choices therefore produce identical transcripts.

On the full loop $(0,1,2,3,4,5)$ the holonomies are $+I_2$ and $-I_2$. Hence
\begin{equation}\label{eq:tracefixture}
 \abs{\tr(P_0P_1P_2P_3P_4P_5)_+
       -\tr(P_0P_1P_2P_3P_4P_5)_-}=4c^6.
\end{equation}
A common commutant must induce the same internal block along the connected identity-edge graph and commute with $X$ and $Y$; it is scalar. Thus this is not an invisible-spectator construction. A common antiunitary equivalence would also imply a unitary one after composition with the native Kramers symmetry, contrary to \eqref{eq:tracefixture}.

Under a common isometric alignment with projector discrepancy at most $d_0$, telescoping the six factors bounds the trace difference by $12d_0$. Each term contains a norm-at-most-$d_0$ difference and another rank-two projector, and so has trace norm at most $2d_0$, independently of padding dimension. The two orbits are separated by at least $c^6/3=1/786432$. Identical data force worst-case estimation error at least half that value. This proves the lower part of Theorem~\ref{thm:sharp}. It is an explicit restricted-measurement realization of an obstruction with earlier quaternionic geometric antecedents~\cite{brehm2001,ettaoui2009}, not a claim to a first six-point congruence phenomenon.

\subsection{Revisiting a label can be essential}
A different fixture distinguishes controller width from the number of distinct labels. On five labels, use $c=1/8$ and
\begin{equation}\label{eq:starfixture}
 U_{12}=iX,\qquad U_{13}=iY,\qquad U_{14}=\pm iZ,
\end{equation}
with all other upper gains equal to $I_2$. Here $G\ge I/2$ and the flat native construction acts on $\C^{10}$.

\begin{proposition}[Real no-revisit blindness]\label{prop:revisits}
For the two menus \eqref{eq:starfixture}, every real symmetric static controller assigning each native label to at most one controller state has the same complete joint spectrum for both signs, at arbitrary strength and real offsets. A real six-state controller with repeated label list
\begin{equation}\label{eq:revisitword}
 (1,2,3,1,4,0)
\end{equation}
distinguishes their actual ground energies at finite strength.
\end{proposition}

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figures/c110_access_fixtures.pdf}
\caption{Two distinct access obstructions. (a) The six-label matching fixture has three nonidentity gains. Omitting any native label removes one complete special edge; the remaining data admit a proper rotation, proving the arbitrary-complex width-five lower bound. (b) The five-label star fixture instead proves blindness of real controllers without label revisits. In (a,b), every unshown upper gain is $I_2$, all radii are $1/8$, and reversed gains are adjoints; these diagrams depict native geometry, not the programmed couplings. (c) Six distinct controller vertices implement the word $(1,2,3,1,4,0)$ for fixture (b). Each programmed ring edge is $K_{ab}=-1/2$, so $\norm K\le1$; strength $1/256$ is equivalent to the unit-edge witness at $1/512$.}\label{fig:revisit}
\end{figure*}

The no-revisit assertion is stronger than equality of simple-cycle traces. Appendix~\ref{app:lower} proves it by a Schur complement whose center block depends only on scalar parts and pairwise vector products. With negative unit ring edges and strength $1/512$, the repeated word has a rigorous energy separation exceeding $1/32768$. These unit edges have controller norm two; rescaling the controller by $1/2$ and the strength by $2$ gives the same physical Hamiltonian with nominal norm one. The lower-bound separation thus fits the normalized access convention.

This proposition is specifically about \emph{real} controllers without revisits. It must not replace the separate arbitrary-complex width-five obstruction \eqref{eq:matchingfixture}. The upper protocol is real and does use revisits, so the distinction matters directly to its resource statement.

\section{Finite readings and rank-uniform recovery}\label{sec:recovery}
The geometric difficulty is concentrated in one decision. A well-conditioned three-dimensional candidate has a detectable orientation contrast; a nearly planar candidate can be reflected with small error. The protocol certifies the first case and pays explicitly for the second, then repairs the block Gram to obtain physical projectors.

We now give a finite protocol using actual noisy minima at one common positive strength. Exact slope data are not an input. The measurement stage obtains all $\binom m2$ radii, all $\Ng=\binom{m-1}{2}$ anchor scalar parts, and all $\binom \Ng2$ off-diagonal vector products through \eqref{eq:dotread}. At most one additional orientation word is measured. Thus, for $m\ge3$,
\begin{equation}\label{eq:Nsingle}
 N_1\le\binom m2+\Ng+\binom \Ng2+1.
\end{equation}
\begin{table}[t]
\centering\small
\caption{Acquired data at one strength. Here $\Ng=\binom{m-1}{2}$. All candidate word traces used to choose the last row are computed classically.}\label{tab:acquisition}
\begin{tabular}{@{}p{0.45\columnwidth}p{0.24\columnwidth}r@{}}
\toprule
Query & Quantity & Readings\\
\midrule
Pair $(i,j)$ & $r_{ij}$ & $\binom m2$\\
Anchor triangle $(0,i,j)$ & $a_{ij}$ & $\Ng$\\
Paired-edge word in (\ref{eq:dotread}) & $v_e\cdot v_f$ & $\binom{\Ng}{2}$\\
Selected orientation word & mirror choice & $\le1$\\
\bottomrule
\end{tabular}
\end{table}

The optional last reading is omitted when no orientation decision is certified. For $m=2$, one pair reading suffices. This is an $O(m^4)$ raw-reading bound, not six readings. Straightforward classical enumeration of words and pivot triples costs $O(m^6)$ real-arithmetic operations; no optimal bit-complexity claim is made.

\paragraph{Decoder order.}
First acquire and clip the radii, then use those same estimates to normalize every ring. Acquire the triangle and paired-edge data in Table~\ref{tab:acquisition}, truncate their real Gram matrix to its three largest positive eigenvalues, and jointly normalize each scalar/vector gain. Compute a maximum-volume pivot and the candidate word contrasts. If the relative and orientation gates below pass, acquire one selected word and choose its mirror; otherwise keep the fallback. Finally assemble, repair and block-normalize the physical Gram. A failed normalization gate returns the trivial bound one. Ties in any finite maximization may be resolved by a fixed label ordering. These are the mathematical decoder operations; Section~\ref{sec:discussion} states the numerical implementation's coverage.

\subsection{Recover a vector Gram, then control its mirror}
The measured scalar parts lie in $[-1,1]$. Equation~\eqref{eq:traceerror} implies entrywise vector-Gram error at most $3\tau$. Retain the three largest positive eigenvalues of the measured Gram (or all positive eigenvalues if $\Ng<3$), and factor the result as $\wt V^{\mathsf T}\wt V$. Normalize each four-vector $(a_{\mathrm{raw},e},\wt v_e)$ to unit length. Under the explicit gate
\begin{equation}\label{eq:normalizationgate}
 \tau\le\frac{1}{32\Ng}\quad(\Ng>0),\qquad b=16\Ng\tau,
\end{equation}
the resulting unit gains $\wh U_e=\wh a_eI+i\wh v_e\cdot\sigma$ have scalar and dot-product entry errors at most $b$.

An $O(3)$ Procrustes alignment has per-gain error at most
\begin{equation}\label{eq:qzero}
 q_0=b+\sqrt{6\Ng b}.
\end{equation}
This estimate does not need a positive singular-value lower bound. Standard Gram and Procrustes perturbation techniques underlie the step~\cite{pumir2021,arias2020}; the subsequent orientation decision must still respect $\SO(3)$.

Choose a triple of columns of $\wh V$ of maximum absolute determinant. Let $M$ be this pivot matrix, $d=\abs{\det M}$, and $s=\sigma_{\min}(M)$. If $d>0$, select a representative with $\det M>0$. Maximum volume implies that every column's coordinates in $M$ have entries of magnitude at most one. Reflection across the least-singular left direction therefore moves every candidate vector by at most $2\sqrt3s$. Whether the unknown Procrustes alignment is proper or improper, there is a proper alignment with gain error
\begin{equation}\label{eq:qfallback}
 q_{\mathrm f}=q_0+2\sqrt3s.
\end{equation}
When the candidate vector rank is at most two, take $s=0$ and reflect in a perpendicular direction. No rank classification of the unknown true configuration is being asserted.

\subsection{A certified orientation, or a paid fallback}
For a full-rank pivot define
\begin{equation}\label{eq:relativegate}
 \gp=s^2-3b,\qquad e=b/\gp.
\end{equation}
Attempt orientation only when $d>0$, $\gp>0$, and $e\le1/2048$. For each admissible word, calculate from the candidate gains
\begin{equation}\label{eq:evenodd}
 \wh F_w=(\wh t_w+\wh t_w^\#)/2,\qquad
 \wh h_w=\wh t_w-\wh t_w^\#.
\end{equation}
Here the hats in \eqref{eq:evenodd} denote predicted traces, not additional physical readings. Select a word maximizing $\wh H=\abs{\wh h_w}$. Put $C_1=131072$ and $\nu=\tau+306b$. If
\begin{equation}\label{eq:orientationgate}
 \wh H>C_1de+2\nu,
\end{equation}
measure the selected word and choose the candidate mirror by the sign of $(\wh t_{\mathrm{meas}}-\wh F_w)\wh h_w$. Otherwise retain the fallback \eqref{eq:qfallback} and do not infer an orientation.

The estimates in Appendix~\ref{app:stability} show that, for positively oriented pivot representatives, the true even part differs by at most $306b$, and the true odd part differs by at most $C_1de$. Thus the decision cannot cross zero under \eqref{eq:orientationgate}. A proper polar-pivot alignment, rather than an unexamined $O(3)$ alignment, then gives
\begin{equation}\label{eq:qcertified}
 q_{\mathrm c}=b+\frac{10b}{\sqrt{\gp}}.
\end{equation}
Use $q=q_{\mathrm c}$ on that branch and $q=q_{\mathrm f}$ otherwise.

For $\Ng<3$, no three-column pivot is needed and $s=0$ in the fallback. If the normalization gate fails, the protocol returns arbitrary physical rank-two projectors with the valid bound one. It does not report unsupported precision.

\subsection{A uniform envelope and physical output}
Set
\begin{equation}\label{eq:envelope}
 \begin{aligned}
 C_0&=49152,\qquad C_b=2C_0C_1+3=12884901891,\\
 S_*&=\max\!\left\{\sqrt{C_bb},\ [4C_0(\tau+306b)]^{1/3}\right\},\\
 Q_*&=b+\sqrt{6\Ng b}+2\sqrt3S_*.
 \end{aligned}
\end{equation}
Every branch satisfies $q\le Q_*$. To see the essential point, a failed relative gate implies $s^2\le2051b$. If the relative gate passes but the orientation gate fails, Lemma~\ref{lem:visibility} gives $d/C_0\le C_1de+2\nu$. Either $s^2\le C_bb$ or $d\le4C_0\nu$; since $d\ge s^3$, both imply $s\le S_*$. On the certified branch, $q_{\mathrm c}\le q_0$. Thus unresolved orientation becomes harmless as the relevant singular value decreases.

Form the Hermitian block matrix $\wh G$ with diagonal $I_2$ and off-diagonal blocks $\wh r_{ij}\wh U_{ij}$ after the selected mirror or fallback. One proper gauge aligns it with the true Gram within
\begin{equation}\label{eq:geometricD}
 \norm{\wh G-G}\le\mathcal D,
 \qquad \mathcal D=(m-1)(u+q).
\end{equation}
It is not legitimate to assume this measured Gram is positive. Define
\begin{equation}\label{eq:repair}
 \begin{aligned}
 C&=(-\wh G)_+,\qquad F=(\wh G+C)^{1/2},\\
 \wh Q_i&=F_i(F_i^*F_i)^{-1/2},\qquad
 \wh P_i=\wh Q_i\wh Q_i^* ,
 \end{aligned}
\end{equation}
where $F_i$ is the two-column block labelled $i$. Since $F_i^*F_i=I_2+C_{ii}\ge I_2$, every normalization is defined.

\begin{theorem}[Finite-reading reconstruction]\label{thm:finite}
Assume \eqref{eq:native}--\eqref{eq:reading}, $0<\varepsilon\le\Delta/4$, and \eqref{eq:normalizationgate}. The preceding protocol uses at most \eqref{eq:Nsingle} real norm-at-most-one controller readings of width at most six and returns physical projectors satisfying, for one common active-span isometry $J$,
\begin{equation}\label{eq:projectorbound}
 \max_i\norm{\wh P_i-JP_iJ^*}
 \le\min\{1,4\sqrt{\mathcal D}\}.
\end{equation}
One may replace $q$ by the uniform $Q_*$ in \eqref{eq:geometricD}. If the observed $\wh\lambda=\Emin\wh G$ satisfies $\wh\lambda>\mathcal D$, the sharper bound is
\begin{equation}\label{eq:positivegram}
 \max_i\norm{\wh P_i-JP_iJ^*}
 \le \frac{2\mathcal D}
 {\sqrt{\wh\lambda-\mathcal D}+\sqrt{\wh\lambda}}.
\end{equation}
For $m=2$, use only the measured pair radius and $q=0$.
\end{theorem}

The repair proof is in Appendix~\ref{app:stability}. The common isometry is explicit: $\sum_iQ_ix_i\mapsto G^{1/2}x$. The same Gram quadratic form on both sides makes this map well defined and isometric even when $G$ loses rank. For fixed $m,\rho,\Delta$, the uniform general-projector bound is $O(u^{1/6})$; on a uniformly positive full-Gram class it is $O(u^{1/3})$. These are conservative sufficient bounds, not optimal exponents. An explicit finite prescription for any desired accuracy appears in Appendix~\ref{app:resources}, completing the upper part of Theorem~\ref{thm:sharp}.

\section{Protected two-strength readout}\label{sec:protected}
The single-strength budget \eqref{eq:uone} balances excitation bias against readout error. A second strength can improve that balance, but only after controlling which compressed sector supplies the minimum. A native gap alone does not give a uniform Taylor remainder for the lowest energy when distinct first-order sectors approach one another.

\subsection{A gap that the protocol can enforce}
Let $H(h)=H^{(0)}+hV$, where $H^{(0)}P=0$, $H^{(0)}\ge\Delta(I-P)$, $P$ is its ground projection, and $\norm V\le1$. All compressed operators below act on their indicated subspaces. Put $Q=I-P$ and
\[
 A=(PVP)|_{\operatorname{ran}P},\qquad
 D=(QH^{(0)}Q)|_{\operatorname{ran}Q}.
\]
Let $\mu=\Emin(A)$, and let $S$ denote the orthogonal projection onto its least eigenspace in $\operatorname{ran}P$. Assume that the rest of $A$ is separated from $\mu$ by $g>0$. Define, on $\operatorname{ran}P$,
\begin{equation}\label{eq:secondorder}
 Z=-PVQ D^{-1}QVP,\qquad
 \nu_2=\Emin\!\left((SZS)|_{\operatorname{ran}S}\right).
\end{equation}
The inverse $D^{-1}$ acts only on $\operatorname{ran}Q$; it is extended by zero in the displayed product. For a routed query, $H^{(0)}=\bigoplus_a H_{\ell_a}$.
For $0<g\le2$ and $0<h\le\min(\Delta/8,g\Delta/4)$, two Schur complements give
\begin{equation}\label{eq:cubicremainder}
 \abs{E_0(H(h))-h\mu-h^2\nu_2}
 \le\frac{8h^3}{g\Delta^2}.
\end{equation}
Appendix~\ref{app:protected} supplies the estimate. No gap is assumed inside $SZS$; second-order splitting of a lowest doublet is permitted. This is an application of degenerate effective-Hamiltonian methods~\cite{bravyi2011}.

For the same frozen nominal controller at strengths $\varepsilon$ and $\varepsilon/2$, put
\begin{equation}\label{eq:richardson}
 R_K=\frac{4y_K(\varepsilon/2)-y_K(\varepsilon)}{\varepsilon}.
\end{equation}
The $h^2$ energy term cancels, and \eqref{eq:reading} gives
\begin{equation}\label{eq:richerror}
 \abs{R_K-\mu_K}
 \le\frac{12\varepsilon^2}{g\Delta^2}
       +\frac{5\eta}{\varepsilon}+3\beta.
\end{equation}
This linear combination is Richardson extrapolation, not a new cancellation principle~\cite{temme2017}. Controller errors are not assumed to cancel. The coefficients $5$ and $3$ account for independently bounded errors at the two strengths.

\subsection{Calibrated pairs and two real sign pilots}
Define
\begin{equation}\label{eq:protectedbudget}
 \begin{aligned}
 g_*&=\rho/16,\\
 u_R&=\frac{12\varepsilon^2}{g_*\Delta^2}
            +\frac{5\eta}{\varepsilon}+3\beta,\\
 v&=\frac{2\varepsilon}{\Delta}+\frac{\eta}{\varepsilon}+\beta.
 \end{aligned}
\end{equation}
A sufficient admissibility condition is
\begin{equation}\label{eq:protectedgate}
 \varepsilon\le\min(\Delta/8,g_*\Delta/4),
 \qquad v+u_R\le\rho/64.
\end{equation}
The pair compression has gap $2r_{ij}\ge2\rho$, so \eqref{eq:richardson} measures every radius with error at most $u_R$ after clipping to $[\rho,1]$.

For a cycle word, construct the normalized real ring from these estimated radii. Let $K_+$ have all negative ring edges and let $K_-$ reverse only its closing edge. The ideal holonomies are $W$ and $-W$, so their minima are
\begin{equation}\label{eq:twosigns}
 -2\kappa\cos(\phi/L),\qquad
 -2\kappa\cos((\pi-\phi)/L).
\end{equation}
Read both signs at the upper strength $\varepsilon$ and select the smaller raw energy. One ideal effective phase is at most $\pi/2$. A sign whose phase is at least $3\pi/4$ has ideal minimum higher than that better choice by more than $\rho/24$, whereas pilot selection loses at most $2(v+u_R)\le\rho/32$. Thus the selected ideal phase is below $3\pi/4$.

For a phase $\theta<\pi$, the normalized ring's lowest doublet is separated by
\begin{equation}\label{eq:ringgap}
 4\kappa\sin(\pi/L)\sin((\pi-\theta)/L).
\end{equation}
For $3\le L\le6$ and the selected phase, this exceeds $\rho/8$. Estimated-radius perturbations lose at most $2u_R\le\rho/32$, so the nominal compression retains gap at least $g_*$. Its quaternionic structure preserves the doublet even though the unknown excited Hamiltonians need not have Kramers symmetry. Actual controller imperfections remain in the raw error budget, not in a symmetry assertion.

Figure~\ref{fig:pilot} shows why changing the closing sign protects the compressed sector. The gap assertion concerns the nominal compressed ring, while errors of the implemented controller are still charged through \eqref{eq:reading}.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figures/c110_sign_pilot.pdf}
\caption{How the two-sign pilot protects the compressed gap. The curves are the exact normalized-ring formulas for $L=6$, with $2\kappa=\rho$. Left: the two signs encode phases $\phi$ and $\pi-\phi$; at least one has phase at most $\pi/2$. Right: the compressed gap collapses as the selected phase approaches $\pi$. The pilot error gate ensures phase below $3\pi/4$, where the ideal gap exceeds $\rho/8$; radius-calibration perturbations still leave at least $g_*=\rho/16$. This is an illustration of Eqs.~\eqref{eq:twosigns}--\eqref{eq:ringgap}, not simulated experimental data.}\label{fig:pilot}
\end{figure*}

Now measure the selected sign at $\varepsilon/2$, reusing its upper-strength pilot. This costs three raw readings per word. If the selected closing sign is $s_c\in\{+1,-1\}$, decode
\begin{equation}\label{eq:protecteddecode}
 \wh t(w)=s_cT_L\!\left(\clip_{[-1,1]}
                   \left(-\frac{R_K}{2\kappa}\right)\right).
\end{equation}
The factor $s_c$ is necessary because the chosen ring encodes $s_cW$. Extrapolation and radius normalization each cost at most $u_R$; hence
\begin{equation}\label{eq:protectedtrace}
 \abs{\wh t(w)-t(w)}\le72u_R/\rho.
\end{equation}

\begin{corollary}[Two-strength finite reconstruction]\label{cor:protected}
Under \eqref{eq:protectedgate}, Theorem~\ref{thm:finite} holds with $u=u_R$ and $\tau=72u_R/\rho$, retaining its normalization and orientation gates. The same geometric decoder uses at most
\begin{equation}\label{eq:Nrich}
 N_R\le2\binom m2+3\left[\Ng+\binom{\Ng}{2}+1\right]
\end{equation}
raw readings for $m\ge3$, all with real nominal controllers of norm at most one and width at most six. A fallback saves the last three readings. For $m=2$, two pair readings suffice.
\end{corollary}

\subsection{Improved error budget, not an oracle optimum}
With negligible $\beta$, minimizing \eqref{eq:uone} gives
\begin{equation}\label{eq:singleopt}
 \varepsilon_1=\sqrt{\eta\Delta/2},\qquad
 u_1^{\min}=2\sqrt{2\eta/\Delta}.
\end{equation}
For the protected protocol the corresponding choice is
\begin{equation}\label{eq:richopt}
 \begin{aligned}
 \varepsilon_R&=(5\eta g_*\Delta^2/24)^{1/3},\\
 u_R^{\min}&=3(12/g_*)^{1/3}(5/2)^{2/3}
                    (\eta/\Delta)^{2/3}.
 \end{aligned}
\end{equation}
The gates hold for sufficiently small $\eta$ at fixed $\rho,\Delta$. Combining this budget with \eqref{eq:envelope} yields sufficient general-projector error $O(\eta^{1/9})$, compared with $O(\eta^{1/12})$ at one strength. On a uniformly positive full-Gram class the respective sufficient exponents are $2/9$ and $1/6$. These are bounds of this decoder, with large constants. At nonzero implementation error the new budget has a $3\beta$ term rather than $\beta$, and it uses more readings.

The quadratic residual bias of \eqref{eq:richardson} is genuine even for a flat pair, but that fact does not prove an unrestricted lower bound. For known unit-flat natives and overlap $r$, the exact pair minimum is
\begin{equation}\label{eq:flatpair}
 E(h)=\frac{1-\sqrt{1+4rh+4h^2}}{2}.
\end{equation}
At $r=1/2$, the estimator's residual divided by $h^2$ tends to $-3/8$. Conversely, with the stronger known-flat promise, \eqref{eq:flatpair} can be inverted at fixed $h$ to give overlap error $O(\eta)$. Appendix~\ref{app:protected} records both facts so that the improvement in \eqref{eq:richopt} is not misreported as an optimal precision law for every energy-query procedure.

\section{Resources, evidence, and limitations}\label{sec:discussion}
\subsection{What the width theorem charges}
Table~\ref{tab:counts} separates the simultaneous width from the number of acquired energies. The two-strength protocol uses two readings for each pair and three for each required word: two upper-strength sign pilots and one lower-strength reading of the selected sign. Classical evaluation of all candidate words is not counted as a physical reading. The counts concern distinct energy queries; obtaining one energy to accuracy $\eta$ may itself require substantial experimental resources.

\begin{table}[tb]
\centering
\caption{Worst-case raw-reading caps for the unseeded protocols. Width is at most six throughout. A fallback omits one reading at one strength or three with protection. Establishing the trusted promises is excluded.}\label{tab:counts}
\begin{tabular}{@{}rrr@{}}
\toprule
Labels $m$ & One strength $N_1$ & Protected $N_R$\\
\midrule
4 & 13 & 33\\
5 & 32 & 86\\
6 & 71 & 198\\
7 & 142 & 405\\
\bottomrule
\end{tabular}
\end{table}

The theorem assumes calibrated identity routing, centered native ground energies, fixed rank two, compatible Kramers structure, a native gap lower bound and a complete overlap floor. It does not certify those promises. It reconstructs the labelled ground projectors on their joint span while allowing unknown nonflat excitation spectra. The cost of ground-energy acquisition, cooling or state preparation, and locality of the routed Hamiltonian are separate questions. The explicit uniform prescriptions in Appendix~\ref{app:resources} can require extremely small sufficient error tolerances; their purpose is to establish a uniform finite guarantee, not a practical precision threshold.

\subsection{What the retained numerical example tests}
A synthetic four-label example has $r_{ij}=1/8$, anchor gains $I_2$, and nonanchor gains $U_{12}=iX$, $U_{13}=iY$, $U_{23}=I_2$. Its imaginary-vector matrix has rank two, but its full block Gram is positive definite and its active span has complex dimension eight. These are different notions of rank. The example tests finite-energy calibration and the favorable observed-positive-Gram bound; it does not test a successful orientation acquisition or sweep through a rank transition.

For flat unit native gaps, the protected run uses $\varepsilon=10^{-8}$, $\eta=10^{-21}$ and $\beta=10^{-14}$. The supplied transcript contains 30 readings of routed Hamiltonians of dimension at most 48, each energy enclosed by exact rational Schur-inertia and LDL calculations with enclosure radius $\eta/4$. Coefficient rounding and returned-number conversion are separately budgeted. The one-strength comparison uses the optimized budget at the same $\eta,\beta$, with simulated input energies. Both runs use the unresolved-orientation fallback and omit the final word reading.

\begin{table*}[t]
\centering\small
\caption{Evaluated sufficient projector bounds for one synthetic fixture, with $\Delta=1$, $\rho=1/8$, $\eta=10^{-21}$ and $\beta=10^{-14}$. The small values use the observed-positive-Gram branch of Eq.~\eqref{eq:positivegram}. All downstream bounds are floating-point evaluations, including for the run with exact input-energy enclosures. They are not observed errors or end-to-end interval certificates.}\label{tab:numerics}
\begin{tabular}{@{}p{0.44\textwidth}ll@{}}
\toprule
Quantity or evidence & One strength & Protected two strengths\\
\midrule
Upper strength $\varepsilon$ & $2.24\times10^{-11}$ & $10^{-8}$\\
Raw energy readings & 12 & 30\\
Input-energy evidence & numerical simulation & exact rational enclosures\\
Orientation branch & fallback & fallback\\
Observed-positive-Gram bound, Eq.~\eqref{eq:positivegram} & $0.02390915$ & $0.002036985$\\
General-projector bound, Eq.~\eqref{eq:projectorbound} & $0.57151$ & $0.16735$\\
Uniform envelope after the cap one & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{table*}

Table~\ref{tab:numerics} compares sufficient bounds for this decoder with different reading counts. Exactness of the protected input enclosures does not extend to the numerical eigenvalues, Gram truncations, square roots, pivot decisions or final bounds. A fully outward-rounded implementation is separate work. In particular, the theorem's uniform rank guarantee is an analytic result, not a conclusion inferred from this single example.

\subsection{Scope and open questions}
The sharpness result applies to a prescribed finite menu and static coherent routing. It does not address arbitrary off-menu affine combinations, time-dependent controls or general circuits. The scalar-excitation, static-multiport and known-reference branches preserved in the supplementary deferred-findings note have different hypotheses and endpoints. In particular, certifying a supplied reference from a small number of energies is not the same task as reconstructing an unknown menu.

Broader operator reconstruction uses still other data. Stessin's published abstract describes reconstruction from a complete proper projective joint spectrum with specified auxiliary operators~\cite{stessin2024}. That full text was unavailable for this comparison, and the separately withdrawn arXiv:2312.06836 is not used as its substitute. The source index distinguishes the versions and reading limits.

The main open quantitative problem is to obtain useful precision and reading tradeoffs for general unknown excitations. The present exponents belong to one conservative decoder and are not minimax rates. Other natural directions are improved constants, validated numerical orientation decisions, incomplete overlap graphs and anisotropic rank-two overlaps. Each would require its own argument or evidence; none is needed to interpret the established width-six theorem.

\section{Verification and reproducibility}\label{sec:verification}
The manuscript supplies analytic proofs independently of formalization status. The qualified Lean~4/mathlib companion~\cite{lean4,mathlib} covers an inherited recovery core: finite short-word visibility and selection, pivot estimates, measured orientation or a proper unresolved-mirror fallback, and physical Gram repair leading to the original native ground projectors under one active-span isometry. Its joined native endpoint uses the protected budget $u_R$ and explicit normalization and finite-error assumptions. It is not an unrestricted substitution theorem for arbitrary readout budgets.

The width-five lower fixture and the complete-spectrum real no-revisit result have written proofs here, but lie outside that accepted formal endpoint. Executable enumeration, literal agreement with every numerical convention, validated floating-point gates, hardware promises and the complete manuscript are also outside it. Lack of a Lean theorem for those items is distinct from a missing analytic proof.

The supplement records the accepted source snapshots, historical build receipts, precise exclusions, separate finite-reference premise extension and numerical evidence. No new Lean compilation is claimed for this revision. The editable package includes the manuscript, figure-generation code, selected verification scripts and a source/version index. It is a review package rather than a public versioned archive; public deposition remains an author decision.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000095&version=1}{Palomar registration} adds five checked statements for ordinary spectroscopy with a common Kramers structure. They cover the data-only reconstruction protocol, exact two-label specialization, and the matching static-spectrum, adaptive-transcript, and uniform projector-error obstructions at width five. \href{https://github.com/LeanPool/lean-pool/pull/1513}{Lean Pool PR~\#1513} is open. The protected-readout discussion and the earlier companion described above have separate scopes.
\par

\paragraph{Author contributions and acknowledgments.}
Mark Gladden directed and orchestrated the research and publication preparation through EQP AI. OpenAI models contributed mathematical proposals, derivations and proof drafts, computation, literature comparison, criticism, formalization and writing. The development and review controls are AI scientific work, not external human peer review. The author acknowledges the cited researchers and the Lean and mathlib communities; citation implies neither participation nor endorsement.

\clearpage
\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\renewcommand{\theHequation}{\thesection.\arabic{equation}}
\section{Quantitative six-step visibility}\label{app:shortwalk}
\setcounter{equation}{0}
This appendix proves Lemma~\ref{lem:visibility}. A gain is written as $(a,v)$ through \eqref{eq:quaternion}; with the Pauli convention used here,
\begin{equation}\label{eq:qproduct}
 (a,v)(b,w)=(ab-v\cdot w,\;aw+bv-v\times w).
\end{equation}
Thus the scalar part of three pure vectors is their determinant. For five pure vectors,
\begin{equation}\label{eq:fiveidentity}
 \scal(abcde)=-\det(a,b,c)(d\cdot e)-(a\cdot b)\det(c,d,e)
 +(a\cdot c)\det(b,d,e)-(b\cdot c)\det(a,d,e).
\end{equation}
The letters in \eqref{eq:fiveidentity} denote vectors, not scalar quaternion parts. In a word of length at most six, the mirror-odd part therefore contains at most
$\binom63+4\binom65=44$ determinant terms. Directed-edge reversals and negative central gains affect signs; the estimates below retain their absolute values.

Let $A$ be the largest determinant magnitude over triples of nonanchor edges forming a triangle or a three-edge path. Let $S,W,M$ denote the corresponding maxima for a star, a wedge plus a disjoint edge, and a three-edge matching. An empty maximum is zero. These are all possible incidence patterns. We show
\begin{equation}\label{eq:patternbounds}
 A\le H_{\mathrm{vis}}/2,\qquad S\le6H_{\mathrm{vis}},\qquad
 W\le384H_{\mathrm{vis}},\qquad M\le49152H_{\mathrm{vis}}.
\end{equation}

\subsection{Triangles, paths, and stars}
A triangle gives mirror difference $\pm2\det(v_e,v_f,v_g)$. A three-edge path closes through two identity-anchor edges, producing a five-step word with the same determinant magnitude. Hence $A\le H_{\mathrm{vis}}/2$.

For a star, orient the three edges as $x=v_{ab}$, $y=v_{ac}$, $z=v_{ad}$ and write $d=\abs{\det(x,y,z)}>0$. The connector $h=v_{bc}$ has each Cramer coefficient in the $x,y,z$ basis bounded by $A/d$, because the three determinants involving it have triangle or path patterns. Thus $\norm h\le3A/d$. If $A>d/12$, then $H_{\mathrm{vis}}>d/6$. Otherwise $\norm h\le1/4$, and its scalar part has magnitude at least $\sqrt{15/16}>3/4$.

The word $(a,b,c,a,d,0)$ has four potentially noncentral gain factors whose vector parts are $x,h,-y,z$. Their scalar parts are retained in the scalar/vector expansion. The principal odd term has magnitude at least $3d/4$; the other three determinant terms each have magnitude at most $A$. Consequently
\begin{equation}
 \abs{t(w)-t^\#(w)}\ge2(3d/4-3A)\ge d.
\end{equation}
Both cases imply $d\le6H_{\mathrm{vis}}$, proving the star bound.

\subsection{A wedge and a disjoint edge}
Take $x=v_{ab}$, $y=v_{bc}$, $z=v_{de}$ with determinant magnitude $d>0$, and let the connectors be
\begin{equation}
 h=v_{ad}=\alpha x+\beta_1y+\gamma_1z,\qquad
 k=v_{cd}=\alpha_2x+\beta y+\gamma_2z.
\end{equation}
Path determinants give $\abs{\beta_1},\abs{\gamma_1},\abs{\alpha_2},\abs{\gamma_2}\le A/d$. The determinant of $h,k,z$ is a star at $d$, so
$\abs{\alpha\beta}\le S/d+(A/d)^2$. Put $B=\max(A,S)$. If $B>d/64$, then $B\le6H_{\mathrm{vis}}$ gives $d<384H_{\mathrm{vis}}$.

Otherwise $\zeta=B/d\le1/64$. At least one of $\abs\alpha,\abs\beta$ is at most $\sqrt{\zeta+\zeta^2}<9/64$. Its connector norm is less than $11/64<1/4$, and the sum of the three determinants it forms with pairs of $x,y,z$ is at most $11d/64$. Use $(a,b,c,0,e,d)$ when $h$ is small or $(0,a,b,c,d,e)$ when $k$ is small. Each word has four potentially noncentral gain factors; the expansion retains the scalar part of each factor as well as its vector part. The principal odd term has magnitude at least $3d/4$, and the other three together contribute at most $11d/64$. Its mirror difference is therefore greater than $d$. This proves the wedge bound.

\subsection{Three disjoint edges}
Take $x=v_{ab}$, $y=v_{cd}$, $z=v_{ef}$ with determinant magnitude $d>0$. Let $B=\max(A,S,W)$ and $\zeta=B/d$. Each Cramer coefficient of the connectors $v_{bc},v_{de},v_{fa}$ is at most $\zeta$, since the corresponding patterns are paths or wedges. If $\zeta>1/128$, then $B\le384H_{\mathrm{vis}}$ gives $d<49152H_{\mathrm{vis}}$.

Suppose instead $\zeta\le1/128$. Each connector has norm at most $3\zeta$. In the six-cycle $(a,b,c,d,e,f)$, the product of their scalar-part magnitudes is at least $1-27\zeta^2$. Every nonprincipal triple determinant among the six vectors is at most $B$: a triple with one connector is controlled by one coefficient; two connectors cost at most $2\zeta^2d\le B$; three cost at most $6\zeta^3d\le B$.

There are 19 nonprincipal three-vector terms and at most 24 five-vector terms from \eqref{eq:fiveidentity}. Five-vector terms with a nonprincipal determinant cost at most $24B$ in total. A principal determinant appearing in a five-vector term is multiplied by a dot product of two connectors, bounded by $9\zeta^2$; these terms cost at most $216\zeta^2d$. Thus
\begin{equation}
 \frac12\abs{t(w)-t^\#(w)}
 \ge d(1-43\zeta-243\zeta^2)>d/2.
\end{equation}
This proves the last bound in \eqref{eq:patternbounds}, and hence \eqref{eq:visibilitybound}. The constants are deliberately conservative. The argument applies to the candidate gain array even when its assembled physical Gram is not positive, which is essential to the later data-based selection.

\section{Recovery estimates and physical Gram repair}\label{app:stability}
\setcounter{equation}{0}
\subsection{Spectral truncation and normalization}
Let $B=V^{\mathsf T}V$ and let $B_{\mathrm{raw}}$ be the measured vector Gram. Scalar and cycle errors at most $\tau$, with scalar estimates in $[-1,1]$, give entrywise error at most $3\tau$, including the diagonal $1-a_e^2$. Therefore
\begin{equation}
 \norm{B_{\mathrm{raw}}-B}\le3\Ng\tau,
 \qquad \norm{\wt B-B}\le6\Ng\tau,
\end{equation}
where $\wt B=\wt V^{\mathsf T}\wt V$ retains at most three positive eigenvalues. The second estimate follows because $B$ is positive of rank at most three, so the discarded eigenvalues and negative part have norm at most $3\Ng\tau$.

The squared norm of $(a_{\mathrm{raw},e},\wt v_e)$ differs from one by at most $t_0=8\Ng\tau\le1/4$. Its norm $r$ lies in $[3/4,9/8]$ and satisfies $\abs{r-1}\le4t_0/7$. For two columns, $\abs{r_er_f-1}\le17t_0/14$. Joint normalization thus gives scalar and dot errors at most $b=16\Ng\tau$, as stated in \eqref{eq:normalizationgate}.

The normalized vector Grams differ by norm at most $\Ng b$. Their positive square roots differ by norm at most $\sqrt{\Ng b}$ and by Frobenius norm at most $\sqrt{6\Ng b}$, since their difference has rank at most six. The minimum orthogonal Procrustes factor distance is no larger than this square-root distance. Including the scalar error yields \eqref{eq:qzero}. The square-root and Procrustes arguments are standard matrix-geometric tools~\cite{arias2020,pumir2021}; no full-rank statistical model is imported into the present deterministic setting.

\subsection{Maximum-volume coordinates and proper orientation}
For a maximum-volume pivot $M$, replacing any column by $\wh v_e$ cannot increase the determinant magnitude. Cramer's rule therefore gives $\norm{M^{-1}\wh v_e}_\infty\le1$. Reflecting in the least-singular left direction moves every candidate vector by at most $2\sqrt3s$. If an $O(3)$ alignment from the preceding paragraph is improper, compose with that reflection; the resulting map is proper. At rank at most two a perpendicular reflection fixes the entire candidate configuration. This proves \eqref{eq:qfallback} without assuming the true rank is observed.

For the certified branch, compare true and candidate representatives with positively oriented selected pivots. Their pivot-Gram discrepancy is at most $3b$, and their cross-dot discrepancy is at most $\sqrt3b$. With $\gp=s^2-3b>0$ and $e=b/\gp\le1/2048$, the true pivot has squared least singular value at least $\gp$. Writing $c_e,\wh c_e$ for the two coordinate vectors gives
\begin{equation}\label{eq:pivotcoordinate}
 \norm{c_e-\wh c_e}\le4\sqrt3\,b/\gp<7e.
\end{equation}
The relative pivot-Gram eigenvalues are within $3e$ of one. If $d_{\mathrm{true}}$ and $d$ are the positive pivot volumes, this implies
\begin{equation}
 \abs{d_{\mathrm{true}}/d-1}\le12e.
\end{equation}
At the stated gate, true coordinate entries have magnitude at most two. Expanding the six products in a three-by-three coordinate determinant bounds its difference by $504e$; candidate determinants have magnitude at most one by maximality. Consequently
\begin{equation}\label{eq:deterror}
 \abs{\det(v_i,v_j,v_k)-\det(\wh v_i,\wh v_j,\wh v_k)}
 \le1024de,\qquad
 \max_{i,j,k}\abs{\det(v_i,v_j,v_k)}\le2d.
\end{equation}

For a word of length at most six, its mirror-even part has at most 76 scalar/dot monomials, with total entrywise Lipschitz coefficient at most 306. These counts can be obtained by expanding the terms with zero, two, four, and six vector factors: their respective maximal numbers are $1,15,45,15$; their maximal scalar/dot degrees give $6+75+180+45=306$. The odd half-difference has at most 44 determinant terms, and its scalar/dot coefficient sensitivity is at most 108. Using \eqref{eq:deterror} and unit bounds on scalar and dot factors gives
\begin{equation}\label{eq:evenodderrors}
 \abs{F_{\mathrm{true}}-\wh F}\le306b,
 \qquad
 \abs{h_{\mathrm{true}}-\wh h}\le131072de.
\end{equation}
For the latter estimate, $2(44\cdot1024+2\cdot108)<131072$, and $b\le e$ because $\gp\le1$.

The measured word has error at most $\tau$. Under \eqref{eq:orientationgate}, \eqref{eq:evenodderrors} both preserves the predicted odd sign and keeps the measured value on the correct side of the predicted even part. This establishes the orientation decision. To obtain the resulting coordinate bound, align the two positive pivots by their proper polar factors. Their Gram square-root difference is at most $3b/(s+\sqrt{\gp})$. Applying the inverse true pivot square root to the cross-dot residual costs at most $4\sqrt3b/\sqrt{\gp}$, and the pivot-square-root contribution costs at most $(3\sqrt3/2)b/\sqrt{\gp}$. Their sum is less than $10b/\sqrt{\gp}$. Adding the scalar discrepancy proves \eqref{eq:qcertified}. A potentially improper Procrustes map alone would not prove this branch.

\subsection{Why the fallback has a uniform modulus}
If the pivot or relative gate fails, $s=0$ or $s^2\le2051b$. Otherwise Lemma~\ref{lem:visibility} applied to the candidate implies $\wh H\ge d/C_0$. Failure of \eqref{eq:orientationgate} gives
\begin{equation}
 d/C_0\le C_1de+2(\tau+306b).
\end{equation}
If $e\ge1/(2C_0C_1)$, then $s^2=\gp+3b\le(2C_0C_1+3)b$. Otherwise $d\le4C_0(\tau+306b)$, and $d\ge s^3$. Thus $s\le S_*$ in every fallback. On the certified branch,
\begin{equation}
 q_{\mathrm c}\le b+10\sqrt{b/2048}\le b+\sqrt{6\Ng b}=q_0.
\end{equation}
The uniform envelope \eqref{eq:envelope} follows. No compactness-only existence argument or positive chirality promise is substituted for these bounds.

\subsection{A common isometry after positivity repair}
A proper rotation of imaginary vectors lifts to a common $\SU(2)$ gauge. In that gauge, every off-diagonal block of $\wh G-G$ has norm at most $u+q$, so the block row estimate gives \eqref{eq:geometricD}. Since $G\ge0$, the negative-part correction $C=(-\wh G)_+$ satisfies
\begin{equation}
 \norm C\le\mathcal D,\qquad
 \norm{\wh G+C-G}\le2\mathcal D.
\end{equation}
The square-root inequality for positive operators yields
$\norm{(\wh G+C)^{1/2}-G^{1/2}}\le\sqrt{2\mathcal D}$.
For completeness, if $\norm{A-B}\le d$ with $A,B\ge0$, operator monotonicity gives
$\sqrt B\le\sqrt{A+dI}\le\sqrt A+\sqrt d\,I$, and reversing $A,B$ proves the inequality.

The columns $G^{1/2}E_i$ are canonical true frames, where $E_i$ inserts $\C^2$ into its label block. The map sending an original frame combination $\sum_iQ_ix_i$ to $G^{1/2}(x_0,\ldots,x_{m-1})^{\mathsf T}$ is well defined and isometric on the joint span, because both squared norms are the same Gram quadratic form. This supplies one common $J$, including at deficient Gram rank.

Each $F_i$ in \eqref{eq:repair} has singular values between $1$ and $\sqrt{1+\mathcal D}$. Normalizing it costs at most $\sqrt{1+\mathcal D}-1\le\mathcal D/2$. Hence the frame discrepancy is at most $\sqrt{2\mathcal D}+\mathcal D/2$, and the projector discrepancy is at most $2\sqrt{2\mathcal D}+\mathcal D$. Combining this with the trivial projector cap proves \eqref{eq:projectorbound}.

If $\wh\lambda>\mathcal D$, then both Grams are positive, no negative-part repair is needed, and their diagonal blocks already equal $I_2$. The positive square-root difference is at most
\begin{equation}
 \frac{\mathcal D}{\sqrt{\wh\lambda-\mathcal D}+\sqrt{\wh\lambda}}.
\end{equation}
Twice this value bounds the projector discrepancy, proving \eqref{eq:positivegram}.

\section{Protected extrapolation estimates}\label{app:protected}
\setcounter{equation}{0}
\subsection{A dimension-independent degenerate estimate}
Use the notation before \eqref{eq:secondorder}, and write $B=(PVQ)|_{\operatorname{ran}Q\to\operatorname{ran}P}$, $C=(QVQ)|_{\operatorname{ran}Q}$, with $D$ as defined there. All identities and Schur complements are on the ground/excited direct sum; inverses are on the excited subspace. The full ground energy satisfies $\abs E\le h$. Thus $D+hC-E\ge\Delta-2h\ge3\Delta/4$. The Schur complement at the lowest energy is positive semidefinite and singular, so
\begin{equation}
 E/h=\Emin\{A-hB(D+hC-E)^{-1}B^*\}.
\end{equation}
The resolvent identity gives
\begin{equation}
 \norm{(D+hC-E)^{-1}-D^{-1}}\le\frac{8h}{3\Delta^2}.
\end{equation}
Replacing the matrix in braces by $A+hZ$, where $Z=-BD^{-1}B^*$, costs at most $8h^2/(3\Delta^2)$ in its minimum.

Separate the lowest compressed eigenspace $S$ from $T=P-S$. Write $\Emin(A+hZ)=\mu+z$. Since $Z\le0$ and $\norm Z\le1/\Delta$, a trial vector in $S$ gives $z\le h\nu_2\le0$. On $T$,
\begin{equation}
 T(A-\mu+hZ-z)T\ge g-h/\Delta\ge3g/4.
\end{equation}
A second Schur complement implies
$h\nu_2-4h^2/(3g\Delta^2)\le z\le h\nu_2$.
Multiplying the two error estimates by $h$ yields a remainder bounded by
$(8/3+4/(3g))h^3/\Delta^2\le8h^3/(g\Delta^2)$ for $g\le2$. This proves \eqref{eq:cubicremainder}, without an excitation upper bound or a gap within the second-order doublet.

\subsection{Why the sign pilot gives the required gap}
For $L=3,4,5,6$, a sign with phase at least $3\pi/4$ is worse than a sign with phase at most $\pi/2$ by at least
\begin{equation}
 \rho\left[\cos\frac{\pi}{2L}-\cos\frac{3\pi}{4L}\right]>\rho/24.
\end{equation}
The following rational lower bound verifies the strict inequality for each of the four lengths:
\begin{equation}
 \cos\frac{\pi}{2L}-\cos\frac{3\pi}{4L}
 \ge\frac{5(157/50)^2}{32L^2}
     -\frac{65(22/7)^4}{6144L^4}>\frac1{24}.
\end{equation}
It follows by integrating $\sin x\ge x-x^3/6$ and using $157/50<\pi<22/7$. The same bounds give
$\sin(\pi/24)>(157/50)/24-((22/7)/24)^3/6>1/8$.

Each upper-strength pilot divided by $\varepsilon$ differs from its ideal normalized minimum by at most $v+u_R$. Therefore the selected ideal phase is below $3\pi/4$. Equation~\eqref{eq:ringgap} then exceeds $\rho\sin(\pi/24)>\rho/8$. Estimated radii perturb the compression by at most $u_R$, so its two spectral clusters lose at most $2u_R\le\rho/32$ of separation. The remaining gap is greater than $3\rho/32$, in particular at least $g_*=\rho/16$.

A generic perturbation could split a lowest doublet. The nominal compression here does not: real controller entries and quaternionic Gram blocks make it commute with the block Kramers antiunitary. The isolated lowest compressed eigenspace therefore remains exactly two-dimensional. Unknown full excited operators can split it at second order, which the preceding estimate explicitly allows. Any non-quaternionic implemented-controller error is handled by Weyl's bound in \eqref{eq:reading}, not by pretending it preserves the symmetry.

At the two strengths, the two cubic remainders contribute
$[4\cdot8(\varepsilon/2)^3+8\varepsilon^3]/(g_*\Delta^2\varepsilon)
=12\varepsilon^2/(g_*\Delta^2)$.
The absolute readout errors contribute $5\eta/\varepsilon$; implementation errors contribute $3\beta$. The frozen-controller requirement is essential. These calculations prove \eqref{eq:protectedbudget} and \eqref{eq:protectedtrace}.

\subsection{A collapsing first-order sector defeats unguarded cancellation}
A simple family shows why a native gap is insufficient for a source-uniform quadratic slope-bias claim. Let $H_0$ have four zero and two unit eigenvalues. Leave two ground states uncoupled. Couple each of the remaining two to one excited state by an identical block
\begin{equation}
 \begin{pmatrix}ha&h/2\\h/2&1\end{pmatrix},
 \qquad a=3h_0/16,
 \qquad 0<h_0\le1/8.
\end{equation}
The native gap is one and $\norm V<1$. At $h=h_0/2$ the block determinant is $h_0^2/32>0$, so the full ground minimum is zero. At $h=h_0$ its determinant is $-h_0^2/16<0$, and the block supplies the negative minimum. The true first-order minimum is zero, but \eqref{eq:richardson} has error at least
\begin{equation}
 -E(h_0)/h_0\ge\frac{h_0}{16(1+h_0/2)}>h_0/18.
\end{equation}
This is a counterexample to an unguarded general perturbative assertion. It is not, by itself, a lower theorem for every native-menu routing protocol. The pilot construction supplies the missing first-order-gap argument in the present allowed experiment.

\subsection{A fixed-estimator bias bound is not a minimax theorem}
For the known unit-flat pair \eqref{eq:flatpair}, expansion gives
\begin{equation}
 E(h)=-rh-(1-r^2)h^2+2r(1-r^2)h^3+O(h^4).
\end{equation}
At $r=1/2$, $[R(h)+1/2]/h^2\to-3/8$. More explicitly, on $0<h\le1/8$,
\begin{equation}
 E^{(3)}(h)=\frac{9(1+4h)}{2(1+2h+4h^2)^{5/2}}\ge3/2.
\end{equation}
For $f(h)=E(h)/h=\int_0^1E'(th)\,dt$, this implies $f''\ge1/2$. Midpoint convexity yields
$\abs{2f(h/2)-f(h)-f(0)}\ge h^2/8$.
Independent bounded errors in the two raw readings can add $5\eta/h$ with the same sign. Thus this particular un-clipped linear estimator has worst-case error at least $h^2/8+5\eta/h$; its unconstrained minimum is $(3/8)(20\eta)^{2/3}$ when the optimizing strength lies in the stated range.

The stronger known-flat promise permits a different estimator:
\begin{equation}
 r=\frac{(1-2E)^2-1-4h^2}{4h}.
\end{equation}
At a fixed positive strength this inverse has error $O(\eta)$. The fixed-estimator lower bound therefore cannot be exported to all energy-query procedures. The separate scalar-excitation reading theorem preserved in the deferred note uses its own nuisance class, estimator, and access restrictions.

\section{Complete-spectrum blindness and a finite revisit witness}\label{app:lower}
\setcounter{equation}{0}
\subsection{Physical realization and irreducibility}
For both fixtures in Section~\ref{sec:width}, block diagonal dominance bounds the Gram below by $[1-(m-1)c]I$. Its positive square root supplies frames with exactly the prescribed overlaps. The quaternionic block structure is preserved by functional calculus, yielding a common Kramers symmetry. The frames span $\C^{2m}$, so the flat natives have no common invisible ambient summand.

If an operator $T$ commutes with every $P_i$, it preserves each frame range and induces an internal block $T_i=Q_i^*TQ_i$. Commutation implies $T_iG_{ij}=G_{ij}T_j$. Identity-gain edges in either fixture form a connected graph, so all $T_i$ agree. The gains $iX$ and $iY$ then force that common block to be scalar, and full span makes $T$ scalar. This supplies the irreducibility used in Theorem~\ref{thm:sharp}.

For the matching fixture, a proper submenu has at most two complete special edges. A common proper rotation maps the associated ordered orthogonal axes to their desired images, including a sign reversal of $Z$ when present; its $\SU(2)$ lift aligns the full sub-Gram. A physical unitary implements that alignment and conjugates any routed Hamiltonian on the submenu, regardless of complex controller entries or repeated labels. This proves exact all-strength blindness, not merely equality of perturbative coefficients.

\subsection{Why the real no-revisit statement concerns full spectra}
For the star fixture \eqref{eq:starfixture}, an injective chosen label list gives a joint operator
\begin{equation}
 L=T\otimes I_{10}-\mathcal V\mathcal V^*,
 \qquad \mathcal V=\diag(Q_i),
\end{equation}
where the real symmetric $T$ includes native identity offsets, arbitrary real detunings, and controller couplings. For real $z$ with $B=zI-T$ invertible, the determinant lemma gives
\begin{equation}\label{eq:detlemma}
 \det(zI-L)=\det(B)^{10}
        \det\!\big(I+[B^{-1}_{ij}G_{ij}]\big).
\end{equation}
If label 1, the star center, is absent, all remaining gains are identity and sign-independence is immediate. Otherwise, the leaf block of the second determinant is $S\otimes I_2$ with real symmetric $S$. On an open interval of sufficiently large $z$, this block is invertible. Its center Schur complement has the form
\begin{equation}
 \alpha I_2-\sum_{i,j}w_{ij}q_iq_j^*,
 \qquad w_{ij}=w_{ji}\in\R,
\end{equation}
where the $q_i$ are center-to-leaf gains. The identity
\begin{equation}
 q_iq_j^*+q_jq_i^*
 =2(a_ia_j+v_i\cdot v_j)I_2
\end{equation}
makes the Schur complement scalar and dependent only on invariants shared by the two signs. Hence \eqref{eq:detlemma} agrees on an open set of $z$ and, by polynomial identity, everywhere. Temporary resolvent invertibility does not restrict the physical controller.

This Schur proof does not claim that simple-cycle agreement alone implies arbitrary-controller cospectrality. Related determinant-cycle methods occur in the gain-graph literature~\cite{cui2024}; the source audit also identifies that alternative route. The real symmetry of $w_{ij}$ is essential. This argument supplies no complex no-revisit lower bound.

\subsection{The repeated word at positive strength}
For the word $(1,2,3,1,4,0)$ with negative unit ring edges, the two compressed minima are $-\sqrt3/8$ and $-1/4$. Here $\norm K\le2$. A ground/excited variational estimate, for $\varepsilon\le\Delta/8$, is
\begin{equation}
 \varepsilon\mu-8\varepsilon^2/\Delta
 \le E_0(L)\le\varepsilon\mu.
\end{equation}
Indeed, the quadratic form on ground/excited component lengths $s,t$ is bounded below by
$\varepsilon\mu s^2+(\Delta-2\varepsilon)t^2-4\varepsilon st$;
its minimum lies at least $\varepsilon\mu-4\varepsilon^2/(\Delta-4\varepsilon)$.

At $\Delta=1$, $\varepsilon=1/512$, the one-sided intervals give separation at least
\begin{equation}\label{eq:finitewitness}
 \frac1{512}\left(\frac14-\frac{\sqrt3}{8}\right)
 -\frac8{512^2}
 =0.00003489970518\ldots>\frac1{32768}.
\end{equation}
The last comparison is exact: after rearrangement it is equivalent to $\sqrt3<7/4$. Reading errors at most $1/131072$ for each energy still leave a strict ordering. The reported full-matrix numerical separation is about $0.00006473937413$, but the guarantee is \eqref{eq:finitewitness}, not that floating-point value. The physical Hamiltonian is unchanged by $K\mapsto K/2$, $\varepsilon\mapsto2\varepsilon$, which puts this witness in the norm-one convention of the main text.

\section{Explicit finite accuracy prescriptions}\label{app:resources}
\setcounter{equation}{0}
The following prescriptions make the finite quantifiers in Theorem~\ref{thm:sharp} explicit. They are sufficient bounds, not optimized experimental settings. Fix $m\ge3$, $\Ng=\binom{m-1}{2}>0$, and desired projector error $\delta\in(0,1]$. With $C_0,C_b$ from \eqref{eq:envelope}, put
\begin{equation}\label{eq:budgettarget}
 \begin{aligned}
 R&=\frac{\delta^2}{16(m-1)},\\
 b_*&=\min\left\{\frac12,\frac R8,\frac{R^2}{384\Ng},
       \frac{R^2}{48C_b},
       \frac{R^3}{512\,3^{3/2}C_0\,307}\right\},\\
 u_*&=\min\left\{\frac R4,\frac{\rho b_*}{1152\Ng},
                         \frac{\rho}{2304\Ng}\right\}.
 \end{aligned}
\end{equation}
For the single-strength protocol choose
\begin{equation}\label{eq:singleresources}
 \varepsilon=\Delta u_*/6,\qquad
 \eta\le\Delta u_*^2/18,\qquad \beta\le u_*/3.
\end{equation}
Then $u\le u_*$, $b\le b_*$, and the normalization gate holds. In the gain envelope, $b\le R/8$, $\sqrt{6\Ng b}\le R/8$, and $2\sqrt3S_*\le R/2$, using $\tau+306b\le307b$. Together with $u\le R/4$, this gives $\mathcal D\le\delta^2/16$, hence \eqref{eq:projectorbound} is at most $\delta$.

For the protected protocol, let $t=\min(u_*,\rho/256)$ and choose
\begin{equation}\label{eq:protectedresources}
 \varepsilon=\Delta\sqrt{g_*t/36},\qquad
 \eta\le\varepsilon t/15,\qquad \beta\le t/9.
\end{equation}
Each term of $u_R$ is at most $t/3$. Since $\sqrt{g_*t}\le\rho/64$, the strength satisfies $\varepsilon\le\Delta\rho/384$, which implies both strength gates in \eqref{eq:protectedgate}. Furthermore,
\begin{equation}
 v+u_R\le\rho/192+(53/45)t
 \le\rho(1/192+53/11520)<\rho/64.
\end{equation}
Thus the sign selection is valid, and the same geometric budget gives error at most $\delta$.

For $m=2$, only the pair radius remains after gauge fixing, so the direct pair bound with $q=0$ suffices. All prescribed strengths and error tolerances can be chosen strictly positive. Their small size may be physically unattractive, especially because $C_b$ is large. No statement here converts them into shot counts, cooling times, or an efficient device realization.

\paragraph{Scale of this sufficient prescription.}
For $m=6$, $\rho=1/8$, $\Delta=1$ and target $\delta=0.1$, direct evaluation gives $u_*\approx5.28\times10^{-28}$. The one-strength prescription has $\varepsilon\approx8.80\times10^{-29}$ and $\eta\lesssim1.55\times10^{-56}$; the protected prescription has $\varepsilon\approx3.38\times10^{-16}$ and $\eta\lesssim1.19\times10^{-44}$, together with its stated $\beta$ allowance. These extremely conservative settings prove finite identifiability uniformly; they are not necessary precision limits or recommended laboratory settings. Posterior bounds for a favorable observed Gram can be much smaller than the uniform envelope, as in Table~\ref{tab:numerics}.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}